\RequirePackage{amsmath}
\documentclass{llncs}
\usepackage{amssymb,booktabs,tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit}
\newcommand{\inpaper}{}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\ind}[1]{\mathbf{1}_{#1}}
\newcommand{\backup}{\mathcal B}
\newcommand{\tablecom}{\mathcal C}
\newcommand{\zk}{\mathrm{IdealZK}^{*}}
\newcommand{\ls}{\log^{*}}
\numberwithin{equation}{section}
\renewenvironment{proof}[1][Proof]{%
  \trivlist\item[\hskip\labelsep\itshape #1.]\ignorespaces
}{\endtrivlist}
\newcounter{protocol}
\newsavebox{\protocolbody}
\newenvironment{protocol}[2]{%
  \par\medskip\begingroup
  \setlength{\fboxsep}{8pt}\setlength{\fboxrule}{.55pt}%
  \begin{lrbox}{\protocolbody}%
  \begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
  \refstepcounter{protocol}\label{#1}%
  \noindent\textbf{Protocol \theprotocol.\enspace #2}\par
  \smallskip\hrule\smallskip
  \setlength{\parskip}{.36\baselineskip}\setlength{\parindent}{0pt}%
}{%
  \end{minipage}\end{lrbox}%
  \noindent\fbox{\usebox{\protocolbody}}\par\endgroup\medskip}
\usepackage[hidelinks,bookmarksdepth=2,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sequentially Fair Leader Election in Few Rounds}}

\begin{document}
\pagestyle{plain}
\title{Sequentially Fair Leader Election in Few Rounds}
\author{}
\institute{}
\maketitle
\thispagestyle{plain}
\vspace{-1.15cm}

\begin{abstract}
How many rounds does it take to elect a leader fairly if a coalition
can choose when to deviate?
Sequential fairness compares winning chances under honest play and
under the coalition's strategy on just the executions where the
coalition changes a message.
We show that constant rounds suffice to limit both the coalition's
relative gain and each outsider's relative loss to any fixed positive
tolerance. The first guarantee holds for coalitions of every size.
For the second, any fixed positive fraction of honest parties suffices.
Both the tolerance and the required honest fraction can tend to zero
with arbitrarily slowly growing round complexity.
This answers a question of Komargodski, Matsuo, Shi and Wu
(CRYPTO 2022) under the same cryptographic assumptions.
One public ranking gives these guarantees for expected seat counts
at every fixed committee size and is exactly uniform under honest play.
\end{abstract}

\begingroup
\small
\leftskip=1cm
\rightskip=1cm
\noindent\textbf{Preliminary findings.}\enspace
Tingyi Lin, Yichen Shi, and Hongrui Xie contributed to this work.
The results arose as a byproduct of earlier work on a problem in
theoretical computer science (algorithmic game theory and mechanism
design).
OpenAI's Codex and Anthropic's Claude drafted the manuscript.
Human researchers have yet to work through the arguments in full
and revise the draft. A cryptographer will join the team in the
next phase.\par
\endgroup

\section{Introduction}\label{sec:intro}

Alice, Bob, Carol and Dan want to elect one of themselves uniformly
at random. Alice and Bob can read Carol's and Dan's last messages
before sending theirs. Suppose they send exactly what the protocol
prescribes unless they can tell that Carol will win. On the occasions
when they do change a message, what chance of winning should we allow
them? Their usual one half would be generous. Had they followed the
protocol on those occasions, they would have lost every time.

Chung, Chan, Wen and Shi~\cite{ccws21} call an election
\emph{sequentially fair} if, on the executions where a coalition
deviates, it can neither raise its own chance of winning nor lower
any outsider's chance by much in relative terms. They gave a protocol
taking a number of rounds doubly logarithmic in the number $n$ of
parties. Komargodski, Matsuo, Shi and Wu~\cite{kmsw22} obtained faster
elections for the ordinary comparison, which averages over all
executions. They asked for elections that \lq\lq satisfy sequential notion
of fairness with less than $\log\log n$ round complexity''~\cite[Section~7,
Question~1]{kmsw22}.

\begingroup
\setlength{\fboxrule}{.55pt}
\setlength{\fboxsep}{8pt}
\smallskip
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\noindent\textbf{\hyperref[thm:main]{Theorem~\ref*{thm:main}} (Main Theorem, informal).}\enspace
\itshape
Under standard cryptographic assumptions, constant rounds suffice
for sequentially fair leader election at any fixed positive error
and honest fraction. The bound on the coalition's chance of winning
holds for all coalition sizes. With arbitrarily slowly growing round
complexity, both the error and the required honest fraction can tend
to zero.
\end{minipage}}\par
\endgroup

\smallskip\noindent
Theorem~\ref{thm:main} in Section~\ref{sec:results} gives the bounds
for each choice of the round parameter. We allow negligible additive
error throughout. The coalition is fixed before play and can use any
efficient strategy, including one that chooses when to deviate after
seeing the honest messages in a round.

\paragraph{One election for every number of seats.}
Our protocol publishes a ranking of all the parties. Honest play
gives every ranking exactly the same probability. Take any fixed
number of seats and award them in order from the top.
We protect each outsider's probability of getting a seat and bound
the coalition's expected number of seats. In the example with two
seats, winning both seats half the time and neither the rest of
the time gives Alice and Bob the same expected count as winning
one seat for sure (Section~\ref{sec:results}).

\paragraph{How much can Alice and Bob learn?}
A natural attempt is to compute a random winner privately and
announce it. If Alice and Bob learn that Carol wins before she does,
they might stop the computation and demand a fresh election.
Even a perfectly fair fresh election would let them win half the
time on an event where they should never win.

Suppose we tell Alice and Bob only which of them ranks higher.
With one seat, Bob cannot win if Alice is ahead. Yet the pair still wins half the
time, and Carol still wins one time in four. Figure~\ref{fig:slots}
shows the six possible placements. The same calculation works for two
seats. Each placement is equally likely, so the pair expects one seat.

\begin{figure}[htb]
\centering
\ifdefined\inpaper\else
  \documentclass[tikz,border=4pt]{standalone}
  \usetikzlibrary{calc}
  \begin{document}
\fi
\begingroup
\definecolor{otgray}{gray}{.12}
\definecolor{otblue}{gray}{.28}
\definecolor{otteal}{gray}{.47}
\definecolor{otorange}{gray}{.68}
\definecolor{otpurple}{gray}{.84}
\def\rankx{10}
\def\sourcex{52}
\def\destx{91}
\def\unitmass{5.5}
\def\control{17}
\begin{tikzpicture}[x=1mm,y=1mm,text=otgray,font=\small,
  every node/.style={inner sep=0pt,outer sep=0pt},
  title/.style={font=\small\itshape},
  prob/.style={font=\normalsize},
  rule/.style={line width=.38pt,draw=otteal}]
\def\band#1#2#3#4{%
  \path[fill=#4] (\sourcex,#1)
    .. controls +(\control,0) and +(-\control,0) .. (\destx,#2)
    -- ++(0,#3*\unitmass)
    .. controls +(-\control,0) and +(\control,0) .. (\sourcex,{#1+#3*\unitmass})
    -- cycle;}
\band{13.75}{17}{1}{otorange!88}
\band{8.25}{5.64}{1}{otorange!88}
\band{2.75}{.14}{1}{otorange!88}
\band{-8.25}{-5.64}{1}{otpurple}
\band{-13.75}{-11.14}{1}{otpurple}
\band{-19.25}{-22.5}{1}{otpurple}
\foreach \start/\finish in {13.75/17,8.25/5.64,-8.25/-5.64,-13.75/-11.14}{
 \draw[otgray!0,line width=.67pt] (\sourcex,\start)
   .. controls +(\control,0) and +(-\control,0) .. (\destx,\finish);
}
\foreach \y/\s/\ink in {2.75/3/otblue,-19.25/3/otteal}
  \fill[\ink] (\sourcex-1,\y) rectangle ++(1,\s*\unitmass);
\foreach \y/\s in {17/1,-11.14/4.05,-22.5/1}
  \fill[otblue] (\destx,\y) rectangle ++(1,\s*\unitmass);
\foreach \y/\ranka/\rankb in
 {16.5/1/2,11/1/3,5.5/1/4,-5.5/2/3,-11/2/4,-16.5/3/4}
  \node at (\rankx,\y) {$(\ranka,\rankb)$};
\foreach \y in {11,-11}{
  \draw[rule] (17.2,\y+7.35) -- (18.5,\y+7.35) -- (18.5,\y-7.35) -- (17.2,\y-7.35);
  \draw[rule] (18.5,\y) -- (20.1,\y);
  \node[prob] at (45.9,\y) {$\frac{1}{2}$};
}
\node at (31,11) {Alice};
\node at (31,-11) {Carol or Dan};
\foreach \y/\name/\num/\den in {19.75/Both/1/6,0/Alice only/2/3,-19.75/Neither/1/6}{
  \node[anchor=west] at (\destx+3.15,\y) {\name};
  \node[prob] at (113,\y) {$\frac{\num}{\den}$};
}
\node[title] at (\rankx,28.8) {Ranks};
\node[title] at (36.5,28.8) {Winner};
\node[title] at (103,28.8) {In the top two};
\end{tikzpicture}
\endgroup
\ifdefined\inpaper\else\expandafter\enddocument\fi
\caption{The ranks of Alice and Bob given that Alice precedes Bob.
Each band carries probability $1/6$. The middle column gives the
winner. The last shows which of Alice and Bob win seats when two
are available.}
\label{fig:slots}
\end{figure}

We let the coalition request a fresh election while it knows only
this much. Once the parties reveal the ranking, anyone who fails
to reveal their assigned information moves to the end. By then the opportunity
to request a fresh election has passed. It follows that the fresh
election, which we call the \emph{backup}, needs only ordinary
fairness. The conversion costs a constant number of extra rounds and
preserves both relative error bounds (Section~\ref{sec:conversion}).

\paragraph{Why ordinary fairness helps.}
One can hide the parties' names, shuffle them, and let the coalition
decide whether to accept the shuffle. The coalition can recognize its
own entries. If it can reject a shuffle in which an outsider comes
first, taking the first entry gives very poor odds to the outsiders.
But in a long enough list the \emph{number} of outsiders near the
front varies little in relative terms. We keep this list and
run a short tournament among its members. Anonymity spreads the loss
over all outsiders. The length we need depends only on the desired
accuracy and the fraction of honest parties. This gives constant
rounds for fixed parameters (Section~\ref{sec:retries}).

Repeated shuffling becomes expensive when few parties are honest.
For a second protocol we select a small group to randomize the
ranking. Everyone remains eligible. One honest member in the group
suffices, provided the group finishes its work before it sees the
honest parties' private numbers. As the round parameter grows, the required honest fraction
and both relative error bounds fall exponentially.
Selecting the group costs an additional iterated logarithm in
the round bound (Section~\ref{sec:masks}).

\subsection{Related work}

\paragraph{Sequential and ordinary elections.}
Chung et al.~\cite[Theorems~3.5 and~5.1]{ccws21} give a logarithmic-round
tournament with negligible error. For a round parameter $R$ between
suitable constant multiples of $\log\log n$ and $\log n$, their
$O(R)$-round construction achieves sequential fairness with
$2^{-\Theta(R)}$ losses and required honest fraction. Their coalition
bound already covers all sizes. Our question is how far the round
count can fall while these three quantities still vanish.

Write $\ls n$ for the number of binary logarithms needed to reach
one or less starting at $n$. For ordinary fairness,
Komargodski et al.~\cite[Theorem~1.1]{kmsw22}
allow $R$ from $\ls n$ up to a constant
multiple of $\log n$. Their loss is $2^{-\Theta(R)}$ and the required
honest fraction is of order $L/R$, where $L$ counts logarithms
until the population falls to $2^R$ or below. They use anonymous
identities to pass from counts of honest parties to the inclusion
probability of a given party~\cite[Claim~4.11 and proof of
Lemma~4.9]{kmsw22}. We use this symmetry at the time a shuffle is
accepted. We bound the expected count among the first $k$ positions for
any fixed number $k$ of seats. One protocol serves every $k$.

\paragraph{Round lower bounds.}
Gelashvili, Goren and Spiegelman~\cite[Assumptions~1 and~2]{ggs22}
impose conditions on how the set of possible winners can change
in a subprotocol. Klein, Komargodski and Zhu~\cite[Section~3.1]{kkz24}
study a model where each round consists of ideal commitments
immediately followed by openings, and a party that quits stays out.
In that model, giving each of $h$ honest parties even a $1/n^2$
chance requires more than $\log(n/h)/(\log\log n+3)$ rounds
against the other $n-h$ parties~\cite[Theorem~2]{kkz24}. Our protocols can keep values hidden
across rounds and bring all parties back for the backup. This
distinction matters for the question in~\cite[Section~1.2]{kkz24}
about the iterated logarithm at a constant honest fraction.

\paragraph{Committees and lotteries.}
The committee guarantee in~\cite[Sections~3.2 and~5.2]{kmsw22}
places an upper bound on size. Our first $k$ positions always
contain exactly $k$ distinct names. Running $k$ separate elections
can give the same winner twice. In a lottery with public utilities,
a coalition may value outcomes in ways unrelated to its size
or to how many members win~\cite{cglps18,was22,tsw24,zw25}.
Here the payoffs are seat counts, and the honest benchmark depends
on the event the coalition selects.

\section{Leader election and rankings}\label{sec:model}

Each party has a private random tape. In a round the parties broadcast
messages, and a coalition can read the other parties' broadcasts before
sending its own. The public transcript determines a ranking. For an
election the first party wins. With two seats the first two parties win
a seat each. In the four-party example Carol expects half a seat under
honest play and Alice and Bob together expect one.

\subsection{Executions}

Let $\lambda$ be the security parameter and $N=[n]$ the parties, with
$\lambda\le n\le\operatorname{poly}(\lambda)$. Logarithms are to base two.
Communication is by synchronous authenticated broadcast. A party's
message in each round has its own slot, with a distinguished value for
silence. Honest messages use only the past transcript and independent
private tapes. There is no initial secret state shared between parties.
The output rule gives a permutation even if messages are missing or
malformed. We count rounds in the worst case. Local computation takes
expected polynomial time, allowing exact uniform sampling by rejection.
All message lengths have polynomial bounds. The upper bound on $n$
keeps computations on the entire ranking efficient in $\lambda$.
The lower bound makes $\log n$ and $\log\lambda$ comparable.

A \emph{static} coalition $A\subseteq N$ is fixed before the tapes
are drawn. Write $H=N\setminus A$ for the honest parties, $h=|H|$
and $p=h/n$. The coalition fraction is $\beta=1-p$.
A strategy $S$ is a nonuniform probabilistic algorithm of expected
polynomial running time. It has the tapes of the parties in $A$,
auxiliary input and its own coins. It controls all the slots of $A$
and can rush, choosing each round's messages after seeing the honest
broadcasts. Authentication prevents it from changing another party's
slot. Fixing membership in advance lets us keep the honest parties'
unrevealed information private throughout a shuffle. We consider nonempty proper coalitions.
The bounds for an empty coalition or for all of $N$ hold by the
output rule and honest uniformity.

We use the experiment of Chung et al.~\cite[Definitions~3.1 and~3.2,
footnote~7]{ccws21}. Draw all tapes once. Let $Y_0$ be the ranking
when everyone follows the protocol and $Y_S$ the ranking when $A$
uses $S$. Let $D$ be the event that a message differs between the
two executions. To decide $D$ on an honest execution we can run $S$
on the honest transcript up to its first different message. Until
then $S$ sees precisely the messages it would see in its own execution.
A change in private computation alone does not count.

\subsection{The two comparisons}

For a ranking $Y$, let $P_k(Y)$ be the set of parties in its first
$k$ positions. We call these positions the \emph{prefix} of length $k$.
An election has $k=1$. A single ranking specifies a nested family of
committees of every size. We fix $k$ before play. The protocol never
takes $k$ as input.

We write $\nu$ for a nonnegative negligible function of $\lambda$,
which may change from line to line and may depend on the strategy.
For a fixed strategy the same error bound can cover every honest party $i$ and every prefix length $k$,
since a nonuniform algorithm can select a worst pair at each parameter.
The two factors $\alpha,\gamma$ lie in $(0,1]$, with $1/\gamma$
polynomially bounded.

\begin{definition}\label{def:fair}
A ranking is uniform under honest play if $Y_0$ is uniform on the
$n!$ permutations. It satisfies \emph{sequential maximin fairness}
with factor $\alpha$ against $A$ if for every $S$, every $i\in H$
and every fixed $k$,
\begin{equation}\label{eq:max}
 \Pr[i\in P_k(Y_S),D]\ \ge\
       \alpha\Pr[i\in P_k(Y_0),D]-\nu .
\end{equation}
It satisfies \emph{sequential cooperative strategy-proofness}
(CSP) with factor $\gamma$ against $A$ if for every $S$ and every
fixed $k$,
\begin{equation}\label{eq:csp}
 \gamma\,\E[\ind D\,|A\cap P_k(Y_S)|]\ \le\
             \E[\ind D\,|A\cap P_k(Y_0)|]+\nu .
\end{equation}
For \emph{ordinary} fairness we require
\begin{equation}\label{eq:ordinary}
 \Pr[i\in P_k(Y_S)]\ge\alpha k/n-\nu,\qquad
 \gamma\,\E|A\cap P_k(Y_S)|\le\beta k+\nu .
\end{equation}
We specify the coalition range separately for each inequality.
\end{definition}

An outsider retains at least an $\alpha$ fraction of the honest
chance. The coalition can multiply its expected seat count by at
most $1/\gamma$, up to negligible additive error.

The right sides of \eqref{eq:max} and \eqref{eq:csp} use the same
event as the left sides. For instance, suppose Alice and Bob withhold
a message only when they can tell that Carol would win. Their honest
chance of winning on this event is zero, though their unconditional
chance is one half. Any multiplicative CSP guarantee must keep their
chance negligible on such an event of noticeable probability.

For the conditional formulation, take $\nu$ positive and large enough
to cover the joint errors, including division by $\gamma$.
If $\Pr(D)\le\sqrt{\nu}$ the exceptional event is negligible.
Otherwise dividing by $\Pr(D)$ costs at most $\sqrt{\nu}$ in additive
error. Conversely, multiplying a conditional inequality by $\Pr(D)$
gives the joint one, since all seat counts are at most $n$. Thus at
$k=1$ we recover the two election definitions of Chung et al.
The honest reference probability on $D$ may be zero.

\subsection{Cryptographic assumptions}\label{sec:assumptions}

We assume enhanced trapdoor permutations and collision-resistant hash
functions secure against nonuniform polynomial-time algorithms. We use
two consequences in different parts of the protocol.

\paragraph{Private outputs with abort.}
Pass~\cite[Corollary~1, Definition~1 and footnote~2]{pass04} gives
constant-round secure computation against a static malicious coalition
of any proper size. We use one execution of a deterministic circuit.
All inputs are fixed before any output is delivered. The ideal adversary
can prevent the computation, or learn its outputs and then withhold
delivery from any subset of honest parties. The joint distribution of
the honest outputs and the adversary's arbitrary output is simulated
up to computational indistinguishability. We need this joint guarantee
to keep a record of a decision made before the ranking is revealed.
Authenticated public messages can be broadcast with the recipient's
name. We schedule honest deliveries synchronously and treat a timeout
as missing delivery.

\paragraph{Public proofs.}
For the ordinary protocols we use the ideal zero-knowledge
functionality $\zk$ of Komargodski et al.~\cite[Section~6.1]{kmsw22}.
To prove a public statement about the existence of a polynomially
checkable witness, a party proves it to each other party. A verifier
can quit and be identified as responsible. With a participating honest
verifier, the prover must give the functionality a valid witness or
be identified as responsible. The public result discloses success or
the responsible party. Two coalition members may coordinate their
result. We reject the prover only on a failure attributed to it.
Consequently a coalition member whose proof we accept has supplied a
witness to an instance with an honest verifier. We can read that
witness in the ideal experiment.

Theorem~6.1 of~\cite{kmsw22} implements all these calls with broadcast
proofs and constant round overhead per round of the ideal protocol.
It requires an a priori polynomial bound on concurrency. We give bounds
on the numbers of attempts and of simultaneous operations and combine
statements by the same prover into one relation where needed.
We apply the theorem to the entire ordinary protocol, including its
output. The two statistics in \eqref{eq:ordinary} can be read from
that output. Neither requires identifying the first deviation inside a
compiled proof.

\paragraph{Notation.}
We collect the symbols used in both fairness comparisons.
\begin{center}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
 & Notation & Meaning\\
\midrule
Parties & $N,A,H$ & Population, coalition, outsiders\\
 & $n,h$ & Sizes of $N$ and $H$\\
 & $\beta,p$ & Fractions in $A$ and $H$, respectively\\
Executions & $S,D$ & Strategy and event of a message change\\
 & $Y_0,Y_S$ & Honest and strategy rankings on the same tapes\\
 & $P_k(Y)$ & First $k$ parties in ranking $Y$\\
Guarantees & $\alpha,\gamma$ & Individual and coalition factors\\
 & $\nu$ & Negligible additive error in $\lambda$\\
\bottomrule
\end{tabular*}
\end{center}

\section{Main result}\label{sec:results}

We give two choices of backup. With \emph{anonymous retries} the
coalition can reject a shuffle before learning which honest party
occupies each position.
With a \emph{masked ranking} a group supplies random offsets to
numbers that determine the order. The first choice allows the number
of rounds to be independent of the number of parties. The second
reduces the sufficient honest fraction for a given accuracy.

Let $R$ be an efficiently computable integer in
$[10,\lfloor\log n\rfloor]$. Put $Q=2^R$ and let
\[
 \delta_R=\sqrt{2R(2R+1)/Q}.
\]
This error is less than one for $R\ge10$. We call $1-\alpha$ and
$1-\gamma$ the two losses. The coalition's allowed multiplier is $1/\gamma$.
In Table~\ref{tab:bounds}, $p_{\min}$ is a sufficient honest
fraction for the maximin guarantee. The last column is valid for
\emph{all} coalitions.

\begin{table}[ht]
\centering
\caption{Worst-case rounds and sequential fairness factors.
The two choices use the same conversion to sequential fairness.}
\label{tab:bounds}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccc@{}}
\toprule
Ordinary protocol & Rounds & $p_{\min}$ & Maximin $\alpha$ & CSP $\gamma$\\
\midrule
Anonymous retries & $O(R)$ & $2/R$ & $1-\delta_R$ &
   $1-\max\{2/R,\delta_R\}$ \\
Masked ranking & $O(R+\ls n)$ & $1/Q$ & $1-1/Q$ & $1-1/Q$\\
\bottomrule
\end{tabular*}
\end{table}

\begin{theorem}[Sequentially fair rankings]\label{thm:main}
Assume enhanced trapdoor permutations and collision-resistant hash
functions. For each $R$ in the specified range and each row of
Table~\ref{tab:bounds}, there is a protocol with the indicated round
bound that always outputs a public permutation and is exactly uniform
under honest play. For every static rushing coalition and every
efficient strategy, the same protocol satisfies \eqref{eq:max}
when $p\ge p_{\min}$ and \eqref{eq:csp} for every $p$, for all
fixed $1\le k\le n$.
\end{theorem}

Two refinements follow from the construction. In the first row
one may take $\gamma=1-\delta_R$ when $p\ge 2/R$. At the upper
endpoint $R=\lfloor\log n\rfloor$, and more generally whenever
$n\le Q^{24}$, $O(R)$ rounds suffice with $\alpha=\gamma=1$
for all coalitions.

For example, take $R=20$. In the first row a tenth of the parties
suffice for each honest party to retain more than 96 percent of its
chance on the deviation event, up to negligible error. The CSP factor
is at least $0.9$ even for larger coalitions, so their expected count
can grow by a factor of at most $10/9$ up to negligible error. In the second row both
losses and the required honest fraction are below one part in a million.
These comparisons concern the dependence of the round count on $n$
and $R$. The constants in the two round bounds need not agree.

\paragraph{One seat.}
Taking $k=1$ gives a public leader. For any fixed positive tolerance
and any fixed positive honest fraction, we can choose a constant $R$
in the first row so that $2/R$ is below the given honest fraction
and both losses are small enough to meet the tolerance.
Even at $R=10$ this gives a constant round bound at an honest
fraction of one fifth, with $\delta_{10}<2/3$.
More generally, let $R$ tend to infinity arbitrarily slowly within
the allowed range. Both losses and $p_{\min}$ tend to zero, even
for $R=o(\ls n)$. Taking $R=\max\{10,\ls n\}$ in the second row for
sufficiently large $n$ gives exponentially small losses in $R$ and
the same bound on $p_{\min}$. Either choice gives the sub-double-logarithmic
round bound asked for in~\cite[Section~7, Question~1]{kmsw22}.

\paragraph{More than one seat.}
Return to the four parties and two seats. With factor one, Alice and
Bob cannot increase their expected number of seats on $D$ by more
than a negligible amount. The comparison concerns their sum. Alice
alone can benefit at Bob's expense. The same distinction matters when
different ranks receive different prizes (Appendix~\ref{app:rewards}).

The overview in Section~\ref{sec:overview} separates the decision to request another draw from
the decision to give up a position. Section~\ref{sec:conversion}
reduces both rows to ordinary fairness. Section~\ref{sec:blocks}
gives two common subroutines, and Sections~\ref{sec:retries}
and~\ref{sec:masks} prove the rows in order.

\section{Technical overview}\label{sec:overview}

\subsection{Which executions pay for the backup?}

Suppose a trusted dealer has chosen a ranking. For each pair the
dealer splits the bit saying who comes first into two random shares,
one for each party. Alice and Bob pool their shares. They read their
comparison, and all their other shares look like independent fair
bits. If either refuses to proceed we run the backup. Otherwise all
parties open their shares. Withholding a share now costs the sender
its place in the order. Every comparison between the remaining
parties can still be read.

Consider Carol's chance in a one-seat election. If the backup retains
nine tenths of her fair chance, using it on a fraction $f$ of
executions can cost her at most $f/40$ overall. We want a ten percent
bound on her loss on $D$. Dividing $f/40$ by $\Pr(D)$ is of little
use. We need to know how often Carol \emph{would have won} on $D$.

Look at the first message that Alice and Bob would change. If it
comes before the opening, they still know only their relative order.
Carol would win one time in four on these executions. They include
every execution that uses the backup. If the first change comes at
the opening, Alice and Bob may know the entire ranking, but Carol's
place can only improve. Thus Carol would have won on at least $f/4$
of all executions counting only those in $D$. This is exactly enough
to pay for the loss of $f/40$.

In the real protocol the dealer is a secure computation with abort.
We use its simulation guarantee twice. Once we let the coalition act
and bound Carol's overall loss. Once we make it send honest messages
while recording when it would have changed one. The latter experiment
counts Carol's honest wins on an event contained in $D$. Only the
two real executions need to share tapes.

\subsection{How much does the right to retry cost?}

Imagine twenty positions, four of them occupied by honest parties.
In each of five independent shuffles the coalition can see which
positions are honest. If it accepts as soon as one of its members is
first, an honest party wins only when all five shuffles put an honest
party first. The probability falls from $1/5$ to $1/3125$.

Consider instead a list of the first $m$ names. For each attempted
shuffle, its honest count has standard deviation at most $\sqrt m$.
Even if the coalition could inspect all five lists before choosing,
the expected shortfall in the selected count would be at most
$\sqrt{5m}$, by bounding the largest deviation by the square root of
the sum of squares. If we can hide which honest party occupies which
position until the choice is final, each of the four bears a quarter
of this shortfall. We now rank the list by pairwise matches. Each
honest party on it has at least a $1/m$ chance of winning, up to
negligible error.

Two details allow this argument to scale. First, we keep the number
of positions fixed when we remove parties responsible for failed
attempts. This gives the same mean count at every attempt. Second,
we retain the dependence of the variance on both population shares.
A loss small relative to the honest count may still be large relative
to a small coalition's count.

\subsection{Letting a small group choose a mask}

In the second protocol each party commits to a private number,
its \emph{ranking key}. We add a vector of offsets, one per party,
called a \emph{mask}, and sort the resulting numbers. For example,
if Alice and Bob start with $2$ and $5$, offsets $4$ and $0$ put
Bob ahead of Alice when the smaller number wins. The coalition
has two ways to affect the mask. It can prevent the parties from
reconstructing the first mask. If it does, a small group supplies
the mask by adding one vector from each member who opens. A coalition
member can see the honest vectors before deciding whether to open.

There may be exponentially many choices of which vectors to include.
We bound the probability that \emph{any} choice gives too few honest
parties in a long prefix. For this purpose it suffices that the
group contain one honest party. Meanwhile the honest ranking keys
stay hidden until the mask is fixed. This makes the honest parties
interchangeable at the moment of choice, just as the hidden names did
in the first protocol. A small coalition cannot prevent reconstruction
of the first mask, so we need the estimate for many choices only when
both population shares are large enough.

\section{From ordinary to sequential fairness}\label{sec:conversion}

Ordinary fairness suffices for the backup even if the coalition can
force the backup after learning its own part of the draw.

\begin{theorem}[Conversion]\label{thm:convert}
Under the assumptions of Section~\ref{sec:assumptions}, let $\backup$
be an $r$-round protocol with a public ranking on every transcript.
Suppose it satisfies either or both ordinary bounds in
\eqref{eq:ordinary} for specified coalition sizes and prefix lengths.
There is an $(r+O(1))$-round protocol with exact honest uniformity
satisfying the corresponding sequential bounds for the same sizes,
lengths and factors. For $k=1$ the backup may output just a leader
if only a leader is required.
\end{theorem}

For instance, to obtain sequential fairness for two seats we need
only the ordinary comparisons for two seats. The backup may use the
entire round budget except for the initial computation and three
broadcasts. We first describe what information the computation gives
each party and then prove the theorem.

\subsection{Sharing a ranking}

For a uniform permutation $\pi$, write $v\prec_\pi u$ if $v$ comes
before $u$. For every pair of parties $u<v$ choose an independent uniform bit $z_{uv}$.
We give each party $u$ a row $x_u$ of bits, one for each other party.
The two entries for the pair $u,v$ are
\[
 x_u[v]=z_{uv},\qquad
 x_v[u]=z_{uv}\oplus\ind{\{v\prec_\pi u\}} .
\]
Given the rows of a set $V$, decode the comparisons within $V$ by
exclusive-or. Put the parties in $V$ first in the decoded order,
followed by the remaining parties in increasing order of their
indices. Denote this ranking by $Z_V$. In particular $Z_N=\pi$.

To treat the two guarantees together we use a payoff $g$ on rankings.
For an outsider $i$ we take $g(Y)=\ind{\{i\in P_k(Y)\}}$ and for
the coalition we take $g(Y)=|A\cap P_k(Y)|$. Denote the mean of
$g$ under a uniform ranking by $b_g$, respectively $k/n$ and $\beta k$.
The conditional means govern the decision to request a backup.
A pointwise comparison governs the later decision to open.

\begin{lemma}\label{lem:rows}
For either payoff, $\E[g(\pi)\mid x_A]=b_g$, where $x_A$ denotes
the collection of rows of the coalition. For every $V\supseteq H$,
\[
 g(Z_V)\ge g(\pi)\quad\text{for an outsider},\qquad
 g(Z_V)\le g(\pi)\quad\text{for the coalition}.
\]
\end{lemma}
\begin{proof}
We expose the rows of $A$ first. Each pair crossing from $A$ to $H$
contributes one fair bit to these rows.
These bits are independent of one another and of all comparisons.
For pairs in $A$ the rows reveal the internal order and independent
masks. Given the internal order, the positions occupied by $A$ still
form a uniform subset of size $|A|$, and each outsider's position
is still uniform. This gives the two conditional means.

Removing members of $A$ and appending them at the end can only move
each outsider up. The coalition count is $k$ minus the outsider
count.\qed
\end{proof}

\subsection{The protocol}

We need a public way to recognize a party's original row. Let
$G$ be a pseudorandom generator stretching $\lambda$ bits to
$3\lambda$ bits. For a bit $b_0$, a uniform challenge $c$ of length
$3\lambda$ and an independent uniform seed $\sigma$ of length $\lambda$,
use Naor's commitment~\cite{naor91}
\begin{equation}\label{eq:naor}
                  (c,G(\sigma)\oplus b_0c).
\end{equation}
Here $b_0c$ is $c$ for $b_0=1$ and the zero string otherwise.
An opening gives $b_0,\sigma$. A challenge permitting both bits to be opened
must be the exclusive-or of two generator outputs. There are at most
$2^{2\lambda}$ such challenges. Thus a uniform challenge binds every
commitment using it except with probability $2^{-\lambda}$.
For any challenge fixed before the seed is drawn, replacing the
generator output by a uniform string hides the bit completely.

\begin{protocol}{prot:rank}{A ranking with one opportunity to use $\backup$}
\textbf{Assign roles.} A designated party broadcasts a uniform
permutation assigning the parties to roles. Use the identity for an
invalid message. Work with roles throughout and map the result back.

\textbf{Deal.} Compute the comparison rows privately. Commit to every
entry by \eqref{eq:naor} with independent challenges and seeds inside
the computation. Each role receives the entire commitment table
$\tablecom$, its row and the openings for that row.

\textbf{Confirm.} Each party broadcasts its table, or $\bot$ if
delivery failed, the data are malformed or its row fails to open.
Unless all broadcasts give the same well-formed table, run $\backup$
once with all parties and fresh tapes. Return its result.

\textbf{Open.} Everyone broadcasts their row and openings. Keep the
set $V$ of roles whose whole rows verify. Return $Z_V$. For an empty
set or inconsistent comparisons use the identity ranking.
\end{protocol}

The backup can be a leader election by itself when only first place
matters. In that case we also return just the first place on the
opening branch. In all cases, failure to open after confirmation
ends the sender's participation in the decoded order.

\paragraph{The circuit and honest completion.}
We implement the deal by a deterministic circuit. Each party privately
inputs an independent uniform string long enough for all the random
choices in the deal. The circuit uses their exclusive-or, in disjoint
segments, for these choices. A malformed input is interpreted as
zeros. The circuit sorts independent $\lambda$-bit numbers with ties
settled by role to draw $\pi$, at statistical cost at most
$\binom n2 2^{-\lambda}$. It releases only the specified outputs.
Each honest party uses fresh coins for the secure computation and
never uses its input string again.

With honest deliveries the computation completes correctly except
with negligible probability. For completion we use the honest execution
of the construction of Pass~\cite[Section~3 and Appendices~A.3.1
and~B]{pass04}. The underlying computation~\cite{bmr90} completes,
and the added proofs of honest behavior have true witnesses.
Completeness and a union bound cover all these proofs. For correctness
on fixed inputs, a nonuniform test can hardwire the correct circuit
outputs and detect any wrong delivered component. Such a component
is impossible in the ideal execution. The negligible bound is uniform
over inputs by choosing a worst input at each parameter. Averaging
over inputs now gives statistical agreement with the circuit except
with negligible probability. In particular, an honest run almost
always passes confirmation and opens all rows.

For exact uniformity, the initial permutation of roles is sampled
by rejection from the $n!$ possibilities. All subsequent honest
algorithms use the roles alone and fresh tapes. Hence even an arbitrary
distribution of the final ranking of roles gives a uniform ranking
of physical parties. For a deviation we may condition on the assignment
and the coalition state just after it. The two means $b_g$ are
unchanged. In comparing messages we include the assignment round.

\subsection{Two uses of simulation}

Write $F$ for the event that the strategy execution uses $\backup$,
and $f=\Pr(F)$. In the honest execution mark the event $E$ that $S$
would first change a message by the end of confirmation. The two
bounds we need are on the payoff when the backup is avoided and on
the honest payoff when the mark is present.

\begin{lemma}\label{lem:sim}
For an outsider,
$\E[\ind{F^c}g(Y_S)]\ge (1-f)b_g-\nu$.
For the coalition,
$\E[\ind{F^c}g(Y_S)]\le (1-f)b_g+\nu$.
For both payoffs,
\begin{equation}\label{eq:flag}
                 \E[\ind E g(Y_0)]= b_g\Pr(E)\pm\nu .
\end{equation}
\end{lemma}
\begin{proof}
We first identify the information available at confirmation in an
ideal deal. We then simulate a coalition that acts and one that
records its decision without acting.

At least one honest input is independent and uniform when the ideal
adversary fixes its inputs. Thus the circuit randomness is uniform
given its state at that point. We may sample the rows in advance and
discard them if the deal never starts. Let $\mathcal T$ be any efficiently
decidable event requiring successful confirmation, determined by the
adversary's state, its outputs, the delivery decisions and the
confirmation messages. Missing honest delivery precludes confirmation.
With full delivery the honest confirmations just repeat the table.
We claim that in this ideal experiment
\begin{equation}\label{eq:ideal}
                    \E[\ind{\mathcal T} g(\pi)]= b_g\Pr(\mathcal T)\pm\nu .
\end{equation}
Replace the generator outputs in commitments to honest rows one by
one with independent uniform strings. A distinguisher can sample the
ranking and all rows itself and evaluate $g(\pi)$, without opening
any replaced commitment. The payoff divided by $n$ is a bounded
efficient test, up to negligible rounding error. After replacement,
the extra information used for $\mathcal T$ is independent of $\pi$ given
$x_A$. Lemma~\ref{lem:rows} gives \eqref{eq:ideal} after we allow
for the sampling error and undo the replacements.

We next let $S$ act. Have the real adversary output its whole state
and the coins needed to continue at the end of the computation.
From the joint outputs we can replay confirmation, then supply the
honest openings if confirmation succeeds. Use silence for an invalid
state. In the ideal replay, at least one honest party confirms the
true table whenever confirmation succeeds. All honest rows open,
and binding at the original commitments restricts the coalition to
its own rows or omissions, except with negligible probability.
Apply Lemma~\ref{lem:rows} pointwise and \eqref{eq:ideal} with $\mathcal T$
equal to successful confirmation. The branch indicator and the
payoff on this branch are efficient tests of the joint outputs.
Simulation gives the first two bounds.

We now use a different adversary. It sends honest messages but runs
$S$ on the same tapes until the first difference. It outputs its
honest rows and openings, the mark so far and the state needed to
finish computing $E$ at confirmation. The mark is complete before
any honest row is opened. In the real replay all rows open and the
order is valid except with negligible probability, hence also in
the ideal replay. Any purported coalition rows that pass against the
true table coincide with the original ones by binding. We replace the replayed ranking by $\pi$ in the ideal experiment
at negligible cost. Take
$\mathcal T$ to be successful confirmation with the mark present in
\eqref{eq:ideal}, and transfer the marked payoff back by joint
simulation. This gives \eqref{eq:flag}.\qed
\end{proof}

The two simulators need not agree on a deviation time. The relation
between $E$ and $F$ comes from the real executions.

\begin{proof}[Proof of Theorem~\ref{thm:convert}]
Write $d_j=\E[\ind D g(Y_j)]$ for $j=0,S$. We first bound how much
of the honest payoff lies on $D$. Before a first difference the two
real executions agree. Thus $E\subseteq D$, and $F\setminus E$
requires an honest confirmation failure. Since the payoffs are nonnegative, \eqref{eq:flag} gives
\begin{equation}\label{eq:charge}
        d_0\ge \E[\ind E g(Y_0)]\ge b_g\Pr(E)-\nu\ge b_g f-\nu .
\end{equation}
We next fix the coalition's state upon entry to $\backup$. Its
continuation is an ordinary strategy against fresh honest tapes.
The ordinary inequalities hold uniformly over polynomial-size states,
since one could hardwire a worst state as advice. Adding the backup
contribution to Lemma~\ref{lem:sim} gives
\[
\begin{aligned}
 \E g(Y_S)-b_g &\ge -(1-\alpha)b_g f-\nu &&\text{for an outsider},\\
 \E g(Y_S)-b_g &\le (\gamma^{-1}-1)b_g f+\nu &&\text{for the coalition}.
\end{aligned}
\]
On $D^c$ the transcripts agree, so
\[
 d_S-d_0=\E g(Y_S)-\E g(Y_0)=\E g(Y_S)-b_g .
\]
By \eqref{eq:charge} we obtain, respectively,
\[
              d_S\ge\alpha d_0-\nu,\qquad
              \gamma d_S\le d_0+\nu .\qquad\qed
\]
\end{proof}

\paragraph{Running times.}
The state argument first applies to strict polynomial time.
An inverse-polynomial violation by an expected polynomial-time
strategy survives a sufficiently large polynomial cutoff by Markov's
inequality, since payoffs and $1/\gamma$ are polynomially bounded.
The time spent running $S$ up to the first difference is bounded by
its running time on the same tapes. For an expected-time simulator
we truncate on its original distribution at a cost smaller than
half the putative distinguishing advantage, then make replacements
only for the bounded algorithm. Uniform sampling by rejection can
likewise be truncated for a test with negligible error. We use this
argument for the ordinary protocols below. Their honest tapes in each
new operation are independent of the state at its start.

\section{Two subroutines for ordinary rankings}\label{sec:blocks}

Both backups start by forming a list of $m$ parties at the front
of a provisional ranking. They use the same procedure to rank the
list. Both also need a public sum whose contributors cannot withdraw
a summand after learning the result. We describe these two operations
in the $\zk$ model of Section~\ref{sec:assumptions}. All comparisons
in this and the next two sections are ordinary.

\paragraph{Committing to a string.}
Before a batch of commitments, every participating party broadcasts
a fresh uniform challenge for \eqref{eq:naor}. Use zero for a
missing or malformed challenge. For each bit the sender commits
under every challenge with independent seeds. It proves that it knows
openings consistent with one legal string. Opening requires all
copies to verify for that string. A single honest challenge binds the
whole batch except with negligible probability. Hiding holds one
seed at a time even for challenges chosen after seeing the honest
challenges. We use all $n$ parties for challenges and verification
in matches, including parties outside the list.

\subsection{Ranking a list of any size}

A match puts two parties in a better and a worse position. We want
the first party to get the better position with probability
$\theta=u_0/v_0$, where $1\le v_0\le n$ and $0\le u_0\le v_0$ are integers.
Use the coin toss of Blum~\cite{blum83} with arithmetic modulo $v_0$.
The first party commits to a uniform integer in $\{0,\ldots,v_0-1\}$
and proves validity as above. The second broadcasts a fresh uniform
integer in the same range. The first opens. It takes the better
position if the sum modulo $v_0$ is less than $u_0$. The first party to
violate a rule gets the worse position. We use disjoint matches in
parallel, with every response due before any opening.

For an honest second party the committed value is fixed before
the response, and refusing to open loses the match. Thus its chance
of the better position is at least $1-\theta-\nu$. For an honest
first party we stop the experiment just after the responses.
Replace its commitments by commitments to zero and give its ideal
proofs the honest result, allowing a verifier to quit as usual.
We can evaluate whether its real integer would win without supplying
any opening. The integer is now independent of the response, so the
first party's chance is at least $\theta-\nu$ in the original
experiment. This replacement preserves the joint strategy across
the other matches. A uniform bound applies at the start of each
layer by the state argument in Section~\ref{sec:conversion}.

The usual tournament keeps only the winners. We retain both halves
and decide which positions are better by their prospects of reaching
the first half of a block.

\begin{lemma}\label{lem:matches}
Starting from any list of $b$ distinct parties, we can rank the list
in $O(\log b)$ rounds so that each honest party reaches its first
$k$ positions with probability at least $k/b-\nu$, for every
$1\le k\le b$. The bound holds from every initial state with fresh
honest tapes.
\end{lemma}

\begin{proof}
We first split the list into a front block of size $a=\lfloor b/2\rfloor$
and a back block of size $b-a$. Each honest party should reach the
front with probability at least $a/b-\nu$. Singletons need no split.
For even $b$, pair the two halves and put each fair match's winner
in front.

For $b=2a+1>1$, label the front positions $\mathsf{F}_1,\ldots,\mathsf{F}_a$ and
the back positions $\mathsf{B}_0,\ldots,\mathsf{B}_a$. Let $\theta_j=1-j/b$ for
$0\le j\le a$. In a first layer match $\mathsf{F}_j$ with $\mathsf{B}_{j-1}$ fairly
for $1\le j\le a$, favoring position $\mathsf{F}_j$ and leaving $\mathsf{B}_a$ alone.
In a second layer match $\mathsf{F}_j$ with $\mathsf{B}_j$ for $1\le j\le a$.
The occupant of $\mathsf{F}_j$ keeps the front position with target probability
$\theta_j$. Position $\mathsf{B}_0$ stays in back.

We chose the first matches by working backwards. The guarantees
from $\mathsf{F}_j$ and $\mathsf{B}_{j-1}$ after the first layer are $\theta_j$ and
$1-\theta_{j-1}$ up to negligible error. The former is larger.
Thus a win in the first layer helps. The guarantees for a matched
party and the unmatched party follow from
\[
 \tfrac12(\theta_j+1-\theta_{j-1})=a/b,\qquad 1-\theta_a=a/b .
\]
We now recurse in parallel in both blocks. By induction the two
continuation bounds, omitting negligible error, are
$\min\{1,k/a\}$ and $\max\{0,(k-a)/(b-a)\}$. The first is at least
the second. Their weighted average is
\[
 \frac{a}{b}\min\{1,k/a\}+
 \frac{b-a}{b}\max\{0,(k-a)/(b-a)\}=\frac{k}{b}.
 \qquad\qed
\]
\end{proof}

For $n\le Q^{24}$ we can rank everyone in at most $24R$ splits
along each path. Summing the individual bounds and taking the
complement gives the ordinary coalition bound with factor one.

\subsection{A sum with identifiable failures}\label{sec:sum}

The second operation adapts the sharing and complaint procedure
of~\cite[Section~6.2]{kmsw22}. The parties can learn enough to
decide whether to prevent reconstruction. A failed reconstruction
must identify many members of the coalition, and on success there
must be just one possible sum.

Let $O$ be the active parties, initially $N$, with $s=|O|$.
Choose a positive integer $t<s$ specifying how many failed receivers
trigger failure. Work over the field $\F_q$ for the smallest prime
$q>n$. Each active party contributes a vector over $\F_q$ subject
to a specified efficient validity test. A dealer supplies shares
of its vector. The same party as a receiver collects one share from
every dealer. These roles have separate validity checks.

\begin{protocol}{prot:sum}{A public sum over $O$ with threshold $t$}
\textbf{Share.} Assign distinct nonzero evaluation points to the
receivers. Each dealer uses Shamir sharing~\cite{shamir79} with
degree at most $s-t-1$ independently in every coordinate. The
constant terms are its input. It commits to all evaluations and
proves knowledge of openings and polynomials with a legal input.
Discard dealers that fail.

\textbf{Resolve complaints.} Each remaining dealer privately sends
each receiver its share and openings. A receiver can complain publicly
about its own missing or invalid share. The dealer must open every
disputed share publicly. Discard it if any required opening fails.
Fix the contributing dealers at this point.

\textbf{Reconstruct.} Every receiver, even a discarded dealer,
broadcasts the sum of its shares from the contributing dealers.
It proves knowledge of openings of these shares with this sum. Let
$J$ contain the receivers with missing, malformed or failed responses.
If $|J|\ge t$, return failure with $J$. Otherwise interpolate from
$s-t$ valid evaluations and return the constant term.
\end{protocol}

All coordinates and all parties in one step act in parallel.
A complaint that receives a valid response supplies the share used
by the receiver. In every protocol, inconsistent data for which a
step specifies no outcome lead to the prescribed failure branch or,
if none is available, the identity ranking. This makes the round
bound and public output rule total even outside the range in which
we use privacy.

\paragraph{Private delivery by broadcast.}
For every private slot the receiver publishes a fresh encryption
key. The sender broadcasts a padded encryption in its own authenticated
slot. Use semantically secure public-key encryption from the assumed
primitives. Set length and time limits and treat an invalid key or
decryption failure as a missing message. For honest endpoints replace
the ciphertexts successively by encryptions of zeros, delivering
the true shares internally. Each challenge key is used once and only
the designated sender's slot is read. The reduction knows the message
to deliver and never needs the challenge secret key for another
ciphertext. The coalition can simulate all slots with a coalition
endpoint in the private-channel experiment. Encryption correctness
and hiding thus cost a negligible amount for the bounded output
statistics of the ordinary protocol.

\paragraph{What the sum reveals.}
Within the ideal proof experiment, replace commitments of honest
dealers to shares for honest receivers by commitments to zero.
Simulate the honest proof results, retaining the verifier's option
to quit. Honest receivers still use the true shares. The replaced
openings are never shown to the coalition, since a complaint can
request only the complainant's own share. Every statement by a
coalition prover is checked against the witness it actually provides
to the ideal instance. The replacements therefore change efficient
output tests by a negligible amount, by \eqref{eq:naor}. This
experiment allows an exact statement about what a receiver learns.

\begin{lemma}\label{lem:sum}
Suppose $H\subseteq O$ and $h\ge2t$. In the replacement experiment,
apart from a negligible binding error, every honest dealer contributes.
Before reconstruction the coalition's view and its fixed contributions
are independent of the honest inputs. Through the decision to accept
the sum, the dependence on honest inputs is only through their sum.
Success recovers the fixed sum. Failure identifies at least $t$
active coalition members. The operation takes constant rounds.
\end{lemma}

\begin{proof}
We compare two choices of honest inputs by preserving every evaluation
seen by a coalition receiver. Let $a_j$ be receiver $j$'s evaluation
point and set
\[
       \Lambda_A(x)=\prod_{j\in O\cap A}(1-x/a_j).
\]
This polynomial is one at zero and vanishes at every coalition point.
Its degree $s-h$ is at most $s-t-1$. For a change $\Delta_i$ in
honest dealer $i$'s input, translate its vector polynomial $F_i$ by
\begin{equation}\label{eq:translate}
              F_i'(x)=F_i(x)+\Delta_i \Lambda_A(x).
\end{equation}
The translation is a bijection on the uniformly sampled nonconstant
coefficients. We keep the remaining coins fixed. All shares delivered
to coalition receivers agree, as do their openings. The replaced
commitments agree as well. Hence the pre-reconstruction transcript,
including all complaints, responses and the list of contributors,
is identical. Honest dealers can answer every complaint. Binding
and the proofs fix the coalition dealers' polynomials before the
first reconstruction message.

If the two honest input sums agree, then
\[
          \sum_{i\in H}(F_i'-F_i)=\Lambda_A\sum_{i\in H}\Delta_i=0 .
\]
All honest reconstruction broadcasts therefore agree. Even the
choice of receivers who fail after seeing these broadcasts is
preserved. Honest receivers know valid openings and cannot be blamed.
Every accepted sum of shares is correct by binding and the witness
check. Fewer than $t$ failures leave at least $s-t$ evaluations for unique interpolation.\qed
\end{proof}

\section{Constant rounds at fixed accuracy}\label{sec:retries}

Our first backup lets the coalition reject some shuffles even after
it has seen the positions of all its own entries. Each rejection
removes at least $t$ coalition members from the next attempt. We keep
$n$ positions throughout. This way the expected number of honest
parties in a fresh prefix stays the same.

In this protocol take $m=Q$, $t=\lfloor n/R\rfloor$ and allow
$T=2R+1$ attempts. These choices give $t\ge n/(2R)$ and $Tt>n$.
To distinguish a position in a shuffle from its owner, we give each
active party a fresh \emph{identifier}, a random string paired with
a one-time signature verification key. A party signs its own role
only when the shuffle has been accepted.

\begin{protocol}{prot:retry}{Anonymous retries}
Start with all parties active. Use fresh randomness at every attempt.

\textbf{Shuffle.} Use Protocol~\ref{prot:sum} to sum the encodings of
the active parties' identifiers and their random contributions to a
permutation. On success recover the multiset of identifiers, sort it,
pad to $n$ slots with blanks and apply the permutation to the slots.

\textbf{Retry.} On failure remove the identified receivers $J$ from
the active set and try again. Use the identity ranking if the active
set has size at most $t$, decoding fails or $T$ attempts run out.

\textbf{Claim.} On success each active party may claim one identifier
that occurs exactly once. It signs its role under that identifier's
key in its own broadcast slot. Keep each uniquely and validly claimed
position. Match all other parties to all other slots in index order.

\textbf{Rank.} Apply Lemma~\ref{lem:matches} to the first $m$ parties.
Leave the rest of the ranking unchanged.
\end{protocol}

\subsection{Encoding a shuffle as a sum}

The qualification and reconstruction steps in Protocol~\ref{prot:sum}
must fix the multiset and the permutation together. We give an
explicit polynomial-length encoding so that a single sum suffices.

\paragraph{Identifiers.}
Use a fresh uniform $\lambda$-bit string and a Lamport verification
key~\cite{lamport79}. For each bit of a role number, the two public
components are $G$ applied to independent seeds. A signature opens
the seed selected by each bit. Signing a different role would require
a preimage for an unopened component. An efficient inverter on
generator outputs distinguishes them from uniform strings by checking
its answer, since a uniform string belongs to the range with probability
at most $2^{-2\lambda}$. Guessing the target key, bit and component
costs only a polynomial factor. Thus even after seeing all honest
claims the coalition cannot make a valid competing claim on an honest
identifier except with negligible probability.

\paragraph{The multiset.}
Let $\ell_{\rm id}$ be the bit length of an identifier. Use the first
$1+\binom n2\ell_{\rm id}$ primes as moduli. For each modulus make one bin per
residue. A nonempty identifier contributes a count of one and its
$\ell_{\rm id}$ individual bits in its residue bin, with zeros elsewhere.
An empty contribution is zero. The validity proof checks this
encoding of one identifier or an empty contribution. Each count
and bit sum is at most $n<q$.

Two distinct identifiers differ by a nonzero integer of absolute
value below $2^{\ell_{\rm id}}$, divisible by at most $\ell_{\rm id}$ primes.
Thus some modulus separates every pair of distinct identifiers.
Choose one maximizing the number of occupied bins. In each occupied
bin divide the bit sums by the count and keep that many copies of
the resulting identifier. The primes and the encoding length are
polynomially bounded. On decoding, verify the encoding against the
recovered multiset.

\paragraph{The permutation.}
Append $\lambda+\lceil\log(n!)\rceil$ field elements. Honest parties
choose these independently and uniformly, independently of their
identifiers. Read their aggregate, including all fixed coalition
contributions, as a base-$q$ integer and reduce modulo $n!$.
Use this number to index permutations in lexicographic order.
A uniform aggregate gives statistical distance at most $2^{-\lambda}$
from a uniform permutation. We may use an exactly uniform permutation
for the following calculation at negligible total cost.

\subsection{Counting honest positions at the chosen attempt}

We show that the first row of Table~\ref{tab:bounds} holds before
the conversion. The key equality is for the joint event of acceptance
and inclusion of a particular party.

\begin{lemma}\label{lem:retry}
Protocol~\ref{prot:retry} takes $O(R)$ rounds. For $p\ge 2/R$ it
satisfies both bounds in \eqref{eq:ordinary} with factor $1-\delta_R$.
For every $p$ it satisfies the coalition bound with factor
$1-\max\{2/R,\delta_R\}$.
\end{lemma}

\begin{proof}
We first work with $p\ge2/R$, so $h\ge 2t$, in the replacement
experiment of Lemma~\ref{lem:sum}. There are always $h$ honest
parties active. Each failure removes at least $t$ distinct coalition
members, so a success occurs by attempt $T$. All statements about
positions below concern the shuffle before claims. We charge the
negligible probabilities of invalid bindings, collisions and failed
claims to the final unconditional bounds.

Fix a prefix length $k\ge m$. Write $\tau$ for the successful
attempt and $X_j$ for the number of honest identifiers in the first
$k$ slots of attempt $j$. After success complete the sequence to
length $T$ with independent virtual shuffles. Given the history
before an attempt, all coalition contributions are fixed before
the honest inputs are revealed, in the sense of Lemma~\ref{lem:sum}.
The sum of the permutation contributions is uniform independently of
the multiset. Each honest identifier has a fresh random part, so the
probability of any collision involving an honest party is negligible.
For the count calculation we distinguish copies even in a collision.
The $h$ honest copies occupy a uniform subset of $n$ positions.

We next relate these positions to individual parties. Permute the
honest identifiers together with their signing keys among the honest
parties, keeping the permutation contributions in place.
Equation~\eqref{eq:translate} preserves the view through the decision
to accept, since the sum of the encodings has not changed. This
bijection preserves probability. No signing key has yet been used.
Conditional on this view, the honest identifiers and their positions,
every assignment of these identifiers to honest parties is equally
likely. Thus for $i\in H$, writing $I_{ij}$ for the event that
$i$'s identifier is in the first $k$ slots at attempt $j$, we have
\begin{equation}\label{eq:anonymous}
       \Pr(\tau=j,I_{ij})=\frac1h\E[\ind{\{\tau=j\}}X_j].
\end{equation}
We need this symmetry only until acceptance. The claims reveal names
but preserve the honest positions except with negligible probability.

We now bound the count lost by letting the coalition choose $\tau$.
Before selection the hypergeometric moments are
\[
 \E X_j=pk,\qquad
 \operatorname{Var}X_j=kp\beta\,\frac{n-k}{n-1}\le kp\beta .
\]
We use no distributional assumption on the selected count. Pointwise
the shortfall is at most the largest absolute deviation. Hence
\begin{equation}\label{eq:selected}
 pk-\E X_\tau
 \ \le\ \E\sqrt{\sum_{j=1}^T (X_j-pk)^2}
 \ \le\ \sqrt{Tkp\beta}.
\end{equation}
If $|A|<t$, failure is impossible and the shortfall is zero.
Otherwise $p,\beta\ge 1/(2R)$. For either share $w\in\{p,\beta\}$,
\[
       \frac{Tkp\beta}{(wk)^2}
          =\frac{T(1-w)}{wk}\le\frac{2RT}{m}=\delta_R^2 .
\]
We apply \eqref{eq:selected} with the two denominators separately. Summing \eqref{eq:anonymous}
over $j$ gives each outsider at least $(1-\delta_R)k/n$ up to
negligible error. Taking the complement of the honest count bounds
the coalition by $(1+\delta_R)\beta k$ up to the same type of error.
The latter estimate uses the denominator $\beta k$ even for a small
coalition.

For $k<m$, apply these estimates at $m$. By Lemma~\ref{lem:matches}
each honest party in the list reaches the first $k$ positions with
probability at least $k/m-\nu$. The lower bound on the expected
honest count is multiplied by the same $k/m$, up to negligible error.
Taking the complement again gives the desired upper bound since
$(1-\delta_R)(1+\delta_R)\le1$. For $k\ge m$ the matches preserve
prefix membership.

We transfer only the unconditional inclusion probabilities and counts
back through the replacements and the proof implementation. The
number of attempts is at most $T$, and ranking the list takes $R$
splits. When $p<2/R$ we need only the fact that the protocol always
returns a permutation, since
\[
 (1-2/R)\E|A\cap P_k(Y_S)|\le (1-2/R)k\le\beta k .
 \qquad\qed
\]
\end{proof}

\section{Exponential accuracy from a small group}\label{sec:masks}

In Protocol~\ref{prot:retry} the number of attempts grows with the
reciprocal of the honest fraction. To reach $p=1/Q$ we replace all
the retries by one opportunity to choose among masks. A small group
provides the alternatives. Its size controls how many alternatives
there can be. Its members have no special claim to the first places.

We already handled $n\le Q^{24}$ in Section~\ref{sec:blocks}.
Throughout this section let $n>Q^{24}$ and use the longer list
$m=Q^{24}$. We first choose a group $C$ of at most $Q^{16}$ parties.
These powers ensure that a tail bound for the honest count on the
list can pay for every subset of $C$.

\subsection{Finding one honest member}

Use Feige's lightest-bin procedure~\cite[Section~3]{feige99}.
Starting with all parties, repeat while the current population
$s$ exceeds $Q^{16}$. Let $L_s=\lceil\log s\rceil$, take a target
bin size $d_s=Q^3 L_s^3$ and use $B_s=\lfloor s/d_s\rfloor$ bins.
Each current party broadcasts a bin, independently and uniformly
for honest parties. Treat an invalid message as choosing the first
bin. Keep the least populated bin, breaking ties by index. Stop with
$C=\varnothing$ on an empty bin. Otherwise $C$ is the final population.

\begin{lemma}\label{lem:group}
This procedure takes $O(\ls n)$ rounds. If $p\ge 1/Q$, then
$\Pr(C\cap H=\varnothing)<Q^{-40}$.
\end{lemma}

\begin{proof}
We first bound the shrinkage, then the loss of honest fraction.
The average bin size $u_s=s/B_s$ satisfies
\[
              d_s\le u_s\le 2d_s\le\sqrt s .
\]
For the last inequality use $2(16R+1)^3\le Q^5$ at $s=Q^{16}$
and monotonicity of $(1+\log s)^3/\sqrt{s}$ thereafter. The floor
in $B_s$ thus costs at most a factor of two. If another reduction
is needed, $2Q^3L_s^3>Q^{16}$, whence $L_s>2^{40}$ and the next
population is at most $4L_s^4$. If a third reduction is needed, the
population after two reductions is at most
\[
             4(3+4\log L_s)^4\le L_s-1\le\log s .
\]
The middle inequality holds at $2^{40}$ and the ratio of its left
side to $L_s-1$ decreases thereafter. This gives the round bound.

Now let $p_s$ be the current honest fraction and
$e_s=1/(QL_s)$. Given the past, the honest count in each bin has
mean $p_su_s$. Let $B_{\rm low}$ be the event that some bin has
fewer than $(p_s-e_s)u_s$ honest parties. The binomial lower tail
and a union bound give
\[
 \Pr(B_{\rm low})
 \le s\exp(-e_s^2u_s/2)\le s\exp(-QL_s/2)\le s^{-4}.
\]
When the threshold is nonpositive the event is empty. Otherwise
every bin meets the threshold on the good event, even if the
coalition chooses its bins last. The lightest bin has at most
$u_s$ parties, so its honest fraction is at least $p_s-e_s$.

Along each path the logarithm of the population at least halves
per step and exceeds $16R$ before every reduction. Summing backwards,
$\sum_s e_s\le2/(16RQ)<1/Q$. Thus no good path loses all honest
parties. Since each size is visited at most once,
\[
        \Pr(C\cap H=\varnothing)\le\sum_{s>Q^{16}}s^{-4}<Q^{-40}.
        \qquad\qed
\]
\end{proof}

\subsection{Choosing the mask before opening the keys}

Use the additive group $\mathcal G=\F_q^{\,n+\lambda}$ with
lexicographic order on its standard representatives. Party $i$ has
a ranking key $K_i\in\mathcal G$. A mask $M\in\mathcal G^n$ changes
its score to $K_i+M_i$. The smallest score comes first. Figure~\ref{fig:choice} marks the
last moment at which the coalition can affect the mask.
For the all-party sum use $t=\lfloor n/(2Q)\rfloor$.

\begin{protocol}{prot:mask}{A masked ranking}
\textbf{Select.} Form $C$ by the lightest-bin procedure. All $n$
parties continue, including those outside $C$.

\textbf{Commit.} Each party commits to its ranking key as in
Section~\ref{sec:blocks}. Honest keys are independent and uniform.
An invalid commitment or proof disqualifies the key. Its owner
may still participate in making the mask.

\textbf{Sum.} Run Protocol~\ref{prot:sum} once on all parties, each
contributing a vector in $\mathcal G^n$. Honest contributions are
fresh, independent and uniform. Let $M^*$ be the sum of qualified
contributions. On success set $M=M^*$.

\textbf{On failure only.} Each $j\in C$ commits to a fresh vector
$V_j\in\mathcal G^n$, uniform and independent for honest parties,
using the statistically hiding commitments below. Once all proofs
are complete, open the vectors. Let $M$ be the sum of $V_j^{\rm open}$ over $j\in C$, where $V_j^{\rm open}$
is the opened vector for a valid opening and zero otherwise.

\textbf{Rank.} Open the ranking keys. Sort the valid parties by
score, breaking ties by index. Append all others in index order.
Apply Lemma~\ref{lem:matches} to the first $m$ parties only.
\end{protocol}

\begin{figure}[htb]
\centering
\ifdefined\inpaper\else
  \documentclass[tikz,border=4pt]{standalone}
  \usetikzlibrary{arrows.meta,calc}
  \begin{document}
\fi
\begingroup
\definecolor{otgray}{gray}{.11}
\definecolor{otblue}{gray}{.29}
\definecolor{otteal}{gray}{.46}
\definecolor{otorange}{gray}{.68}
\definecolor{otpurple}{gray}{.87}
\def\commitx{8}
\def\reconx{32}
\def\branchx{47}
\def\choicex{71}
\def\cutx{83}
\def\openx{94}
\def\sortx{112}
\def\branchheight{9.5}
\begin{tikzpicture}[x=1mm,y=1mm,font=\small,text=otgray,
 every node/.style={inner sep=0pt,outer sep=0pt},
 line cap=round,line join=round,
 pathline/.style={draw=otgray,line width=.75pt},
 direction/.style={pathline,-{Stealth[length=1.9mm,width=1.55mm]}},
 stagepoint/.style={circle,minimum size=1.8mm,fill=otgray},
 decision/.style={circle,minimum size=2.55mm,draw=otgray,line width=.75pt,fill=otgray!0},
 routelabel/.style={font=\small\itshape,text=otblue},
 secondary/.style={font=\footnotesize,text=otblue}]
\draw[otteal,line width=.52pt,dash pattern=on 2.1pt off 1.8pt] (\cutx,-16.9) -- (\cutx,17);
\foreach \start/\finish/\middle/\head in
 {0/81/40.5/{Honest keys hidden},85/119/102/{Mask fixed}}{
  \draw[otorange,line width=.4pt] (\start,17.5) -- (\finish,17.5);
  \node[routelabel] at (\middle,20.6) {\head};
}
\draw[pathline] (0,0) -- (\reconx,0);
\draw[direction] (\reconx,0) .. controls +(7,0) and +(-7,0) ..
  (\branchx,\branchheight) -- (\choicex-1.25,\branchheight);
\draw[direction] (\reconx,0) .. controls +(7,0) and +(-7,0) ..
  (\branchx,-\branchheight) -- (\choicex-1.25,-\branchheight);
\foreach \level in {1,-1}{
 \draw[pathline] (\choicex,\level*\branchheight) .. controls +(7,0) and +(-7,0) .. (\cutx,0);
 \node[decision] at (\choicex,\level*\branchheight) {};
}
\draw[direction] (\cutx,0) -- (119,0);
\foreach \xpos in {\commitx,\reconx,\openx,\sortx}
  \node[stagepoint] at (\xpos,0) {};
\node[anchor=south] at (\commitx,2.7) {Commit $K_i$};
\node[anchor=north] at (26,-2.7) {Reconstruct};
\node[routelabel] at (42,13.1) {success};
\node[routelabel] at (42,-13.1) {failure};
\node[anchor=south] at (69,12.1) {$M=M^*$};
\node[anchor=north] at (65,-12.1) {$M=\sum_{j\in C} V_j^{\rm open}$};
\node[anchor=south] at (56,-6.5) {Open vectors};
\node[anchor=south] at (\openx,2.7) {Open $K_i$};
\node[anchor=north] at (108,-2.7) {Sort $K_i+M_i$};
\end{tikzpicture}
\endgroup
\ifdefined\inpaper\else\expandafter\enddocument\fi
\caption{Open circles mark the choice of mask. Success fixes the sum
$M^*$ of qualified contributions. On failure, a missing or invalid
opening contributes zero. The keys open only after the dashed line.}
\label{fig:choice}
\end{figure}

\paragraph{What can be fixed at the end of the sum?}
Assume $p\ge1/Q$. We have $h\ge2t$, so Lemma~\ref{lem:sum}
applies. In its replacement experiment, the sum $M^*$ of the
qualified contributions is uniform conditional on the keys and the
history before reconstruction, since the honest contributions are
fresh. On success $M=M^*$. The coalition can cause failure after
learning about $M^*$, so we will bound the probability that $M^*$
is bad before imposing success. For $|A|<t$ it cannot cause failure.

\paragraph{Why hiding the keys suffices.}
At the moment $M$ is fixed, form a provisional order using all
committed keys, with zero for disqualified keys, as if every key
were opened. Binding ensures that real openings can only move
coalition members to the end. This can only help an outsider in
the provisional order.

In the ideal proof experiment stop just before opening keys.
Replace the honest key commitments by commitments to zero, retaining
the original keys privately. As in Section~\ref{sec:sum}, simulate
the honest proof results and check each coalition witness as supplied.
The experiment knows all valid coalition keys from those witnesses.
It can therefore test any outsider's provisional position and the
honest count for the \emph{selected} mask in polynomial time.
It never has to open a replaced commitment. The replacement costs
negligible error for these tests. In the resulting experiment,
conditional on the coalition view, its keys and the selected mask,
the honest keys remain independent and uniform. No step that chooses
the mask uses them.

For the analysis break ties by an independent uniform order.
A tie involving an honest score for the selected mask has probability
at most $n^2/|\mathcal G|$. Ties solely within the coalition do not
change any honest position. Thus if $Z$ is the honest count in a
fixed prefix of the provisional order, each honest party's probability
of occupying that prefix is $\E Z/h$, up to negligible error. This
use of exchangeability precedes every opening of a ranking key.

\subsection{How many masks can the group offer?}

A party in $C$ may see every honest vector before opening its own.
We will take a union bound over all possible subsets of parties
that open. Testing this union could take exponential time. For
the group vectors we therefore need statistical hiding, even though
computational hiding sufficed for the ranking keys.

\paragraph{Committing to group vectors.}
We use a variant of the commitment of Halevi and Micali~\cite{hm96}.
Each of the $n$ parties broadcasts a fresh key for a collision-resistant
function with $w_{\rm out}$ output bits. Interpret every malformed key by a
fixed total function with the same output length. For a $b_V$-bit
vector encoding $v_{\rm enc}$, take $\ell_V=w_{\rm out}+b_V+2\lambda$ input bits.
Under each key, with function $\mathcal H$, choose an independent uniform
$z\in\{0,1\}^{\ell_V}$ and a uniform binary $b_V$ by $\ell_V$
matrix $B$. Send
\[
                         (\mathcal H(z),B,Bz\oplus v_{\rm enc}).
\]
Matrix multiplication is over the binary field. Prove knowledge
of openings to one valid vector under all keys. Opening requires
$v_{\rm enc}$ and all the corresponding strings $z$.

Under any one honest key, a valid opening to a vector different
from the one in the coalition prover's witness supplies two distinct
inputs with the same function value. The reduction can embed the
honest key, which requires no secret state, and read the witness in
the ideal proof instance with an honest verifier. This excludes a
change of vector in the actual opening except with negligible
probability. We use binding before comparing distributions.

\begin{lemma}\label{lem:choices}
Suppose the sum fails and $C\cap H\ne\varnothing$. Treat a
disqualified group contribution as zero. Except for a negligible
binding error the mask is in the family
\begin{equation}\label{eq:family}
 \left\{U+\sum_{j\in I}V_j\ \middle|\ I\subseteq C\cap A\right\},
 \qquad U=\sum_{j\in C\cap H}V_j .
\end{equation}
At the end of the group proofs, consider the joint law of the
coalition's view, its submitted witnesses, all ranking keys, the
coalition vectors and $U$. Resampling $U$ uniformly and independently
of the other entries changes this law by negligible statistical
distance.
\end{lemma}
\begin{proof}
We fix the history on entry to the group step. Binding gives membership in
\eqref{eq:family}. For hiding, fix any key, even one chosen by the
coalition. Write $N_y$ for the number of preimages of $y=\mathcal H(z)$.
Given $y$, two independent samples from its preimages have equal
images under $B$ with probability at most $2^{-b_V}+1/N_y$ averaged
over $B$. Thus the expected squared Euclidean distance of the law
of $Bz$ given $y,B$ from uniform is at most $1/N_y$ given $y$.
By Cauchy--Schwarz, the average statistical distance is at most
\[
 \tfrac12\sqrt{2^{b_V}\E_y[1/N_y]}
 \ \le\ \tfrac12\sqrt{2^{b_V+w_{\rm out}-\ell_V}} .
\]
This is the usual leftover hash estimate~\cite[Lemmas~2.2 and~2.4]{dors08}.

We replace the masked strings $Bz\oplus v_{\rm enc}$ by uniform strings one
copy at a time. The bound is uniform in $v_{\rm enc}$, so we can retain
every honest vector and every ranking key in this comparison.
The ideal proof results and the coalition's subsequent choices
through the end of the proofs are postprocessing, using fresh coins
and the coalition's earlier information. Once all strings are
replaced, the honest vectors are independent of that information.
Their sum is uniform since at least one is present. Restoring the original marginal costs at most this distance again.\qed
\end{proof}

We use the independent sum only to bound an event about the entire
family. It requires no simulated opening consistent with a resampled
vector. This is why the statistical distance is paid once, even
when the family is exponentially large.

\subsection{From the honest count to both factors}

We now use the number of possible masks to choose the length of the
list. We need the loss in the honest count to be small compared
with both population shares.

\begin{lemma}\label{lem:mask}
For $n>Q^{24}$, Protocol~\ref{prot:mask} takes $O(R+\ls n)$
rounds and satisfies \eqref{eq:ordinary} with $\alpha=\gamma=1-1/Q$,
for $p\ge1/Q$ on the individual bound and all $p$ on the coalition
bound.
\end{lemma}

\begin{proof}
We first treat $p\ge1/Q$ and a fixed $k\ge m$. For any candidate
mask uniform given the keys, the scores are independent and uniform.
With the auxiliary tie rule its order is a uniform permutation.
Set $\eta=1/(32Q^2)$. For this candidate the probability of fewer
than $(p-\eta)k$ honest positions is at most
$\exp(-2\eta^2 k)$ by Hoeffding's bound for sampling without
replacement~\cite[Section~6]{hoeffding63}.

Apply this estimate once to $M^*$ before selection. On the failure
branch with an honest group member, condition on the view in
Lemma~\ref{lem:choices} and all keys in its independent experiment.
For each fixed $I$ the candidate in \eqref{eq:family} is uniform.
The coalition can choose $I$ after seeing the vectors, but there are
at most $2^{Q^{16}}$ candidates. One independent tie order can serve
them all. By Lemmas~\ref{lem:group} and~\ref{lem:choices}, the
honest count $Z$ for the selected mask satisfies
\begin{align}
 \Pr[Z<(p-\eta)k]
 &\le Q^{-40}+(1+2^{Q^{16}})\exp(-Q^{20}/512)+\nu
       \nonumber\\
 &\le 2\eta+\nu .\label{eq:tail}
\end{align}
Indeed $Q\ge1024$ gives $Q^{20}/512\ge2Q^{16}$.
We conclude that $\E Z\ge(p-3\eta)k-\nu$.

We next compare the loss with each share. If $|A|<t$, reconstruction
always succeeds up to negligible error and $\E Z=pk\pm\nu$.
Otherwise $\beta\ge t/n\ge1/(4Q)$. With $\xi=1/(8Q^2)$ we have
\[
 \E Z\ge(p-\xi)k-\nu,\qquad
 p-\xi\ge(1-1/Q)p,\qquad (1-1/Q)(\beta+\xi)\le\beta .
\]
Exchangeability gives the individual bound by dividing by $h$.
Taking the complement gives the coalition bound. We can now return
to real key commitments for the selected mask. Moving parties with
invalid openings to the end preserves the two inequalities for the
actual prefix.

For $k<m$ we apply the estimates at $m$ and use the continuation
bound $k/m-\nu$ of Lemma~\ref{lem:matches}. As in
Lemma~\ref{lem:retry}, we apply it both to the given party and to
the honest count before taking the complement. For $p<1/Q$ the
coalition bound follows from $(1-1/Q)k\le\beta k$.

Only group selection takes $O(\ls n)$ rounds. There is one sum,
one possible group opening and at most $24R$ levels of splits.
The proofs, vectors and matrices have polynomial total length.
The protocol adds just the vectors that open and never enumerates
\eqref{eq:family}.\qed
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We apply the public proof theorem of Section~\ref{sec:assumptions}
to each backup. It applies because we have a polynomial bound on
the number of calls before play begins. Since inclusion and seat
counts are efficiently testable, the ordinary bounds carry over.
Use Lemma~\ref{lem:retry} for the first row
of Table~\ref{tab:bounds} and Lemma~\ref{lem:mask} for the second.
When $n\le Q^{24}$, Lemma~\ref{lem:matches} on all parties gives
factor one for both ordinary comparisons. In each case apply
Theorem~\ref{thm:convert} once, simultaneously for all fixed prefix
lengths.\qed
\end{proof}

\section{Discussion}\label{sec:discussion}

\paragraph{What has to be elected?}
The small group in Protocol~\ref{prot:mask} need only intersect the
honest set. A party left out of the group can still win the election.
In particular, suppose one could select at most $Q^{16}$ parties in
$O(R)$ rounds, missing each fixed honest set of size at least $n/Q$
with probability at most $1/(32Q^2)$. Substitution in
\eqref{eq:tail} would give the second row of Table~\ref{tab:bounds}
in $O(R)$ rounds even for $R=o(\ls n)$. Can one obtain this bound
on the honest fraction and the two losses below the iterated
logarithm? The anonymous retries give constant rounds for fixed
accuracy but require a larger honest fraction in that range.

\paragraph{What does a round cost?}
The comparison rows use one bit per endpoint of every pair before
commitments. The public sum proves consistency of polynomially many
shares, and the encoding of the shuffle uses a separate array for
each modulus. These costs can be large even for a short list.
An election with small messages would need to economize on the
information sent before anyone knows whether a backup is needed.

\paragraph{Which payoffs are protected?}
A common nonincreasing schedule of rank prizes is a nonnegative
combination of prefix prizes and a constant. Proposition~\ref{prop:rewards} in
Appendix~\ref{app:rewards} gives the converse for the two properties
of our comparison rows. Section~\ref{app:tickets} explains how to
draw weighted tickets. More general lotteries may
permit other ways of distributing the private information.
Proposition~\ref{prop:tables} in Appendix~\ref{app:tables} characterizes the possibilities with a
single opening and a fixed backup in a finite dealer model.

\paragraph{When does the comparison start?}
In Definition~\ref{def:fair}, honest play is the benchmark until the
first message change. Suppose a controller can first speak for a
coalition and then return control to the prescribed programs without
giving them its private memory. Require protection for outsiders
again from this point on. For a uniform election, maintaining the
initial coalition bound and protecting each outsider at every
handover requires $\omega(\log n)$ rounds if both factors stay
bounded away from zero. Two complementary groups of almost equal
size suffice for this conclusion (Proposition~\ref{prop:recovery} in
Appendix~\ref{app:continuation}).
Returning the private memory can change the benchmark. The ability
to replay from the original tape and public transcript is essential
to this lower bound.

\clearpage
\pdfbookmark[1]{References}{references}
\bibliographystyle{splncs04}
\bibliography{references}
\clearpage
\appendix
\renewcommand{\theHsection}{supp.\Alph{section}}
\renewcommand{\theHsubsection}{\theHsection.\arabic{subsection}}
\renewcommand{\theHequation}{\theHsection.\arabic{equation}}
\pdfbookmark[0]{Supplementary material}{supplement}
\section*{Supplementary material}
\section{Rank prizes and tickets}\label{app:rewards}

\subsection{When do the comparison rows work?}

Suppose party $i$ receives $w_{i,j}$ at rank $j$. Bound the total
payoff of $A$ from above and each outsider's payoff from below.
For example, with three parties and first prizes $1,2,1$ respectively,
the coalition of parties 1 and 2 can raise its prize from one to two
by withholding the first row in the order $(1,2,3)$.
We characterize the prizes for which the two properties used in
Lemma~\ref{lem:rows} hold exactly.

\begin{proposition}\label{prop:rewards}
For $n\ge3$, conditional means given $x_A$ equal unconditional
means and withholding rows of $A$ weakly improves both comparisons
for all nonempty proper coalitions if and only if
\[
             w_{i,j}=c_i+v_j,\qquad v_1\ge\cdots\ge v_n=0 .
\]
\end{proposition}

\begin{proof}
We first move the party immediately ahead of an outsider to the
end. The outsider's guarantee implies that each prize schedule is
nonincreasing. Fix a party in first place and put everyone else in
the coalition. From any order of this suffix we can reach any other
by moving its parties to the end one at a time in the target order.
The coalition's total never increases. Reversing the construction
shows it is constant. Swapping two adjacent parties gives
\[
         w_{i,j}-w_{i,j+1}=w_{i',j}-w_{i',j+1}
                  \qquad (2\le j<n).
\]
For any two parties we can put a third one first.

We next subtract the last prize $c_i=w_{i,n}$ and the common
suffix prizes, extending the latter by $v_1=v_2$ for now. These
terms have constant conditional means by Lemma~\ref{lem:rows}.
Only the increment $w_{i,1}-w_{i,2}$ for first place remains.
Given the internal order of a pair, its earlier member wins with
probability $2/n$ and its later member cannot win.
Constancy of the pair's conditional mean makes the increments equal.
Add the common increment to $v_1$.

Conversely, both properties follow from Lemma~\ref{lem:rows} and
\[
            v_j=\sum_{k=1}^{n-1}(v_k-v_{k+1})\ind{\{j\le k\}} .
            \qquad\qed
\]
\end{proof}

For nonnegative prizes $c_i\ge0$. For efficiently computable prizes
of polynomial bit length and magnitude, summing \eqref{eq:max}
and \eqref{eq:csp} with these weights gives the same sequential
factors. This holds because the personal constants contribute equally on both sides.
The necessity statement concerns the comparison rows and their
decoding rule.

\subsection{Drawing numbered tickets}\label{app:tickets}

Give party $i$ a positive integer number $q_i$ of tickets, with
polynomial total $n_{\rm tick}=\sum_i q_i$. Run Theorem~\ref{thm:main}
on the tickets as separate parties with independent tapes, using
$n_{\rm tick}$ for the population parameter. Each owner broadcasts
in an ordered vector of authenticated ticket slots, with one
canonical encoding and a missing-message symbol in each slot.
A change in a physical message is exactly a change in a ticket slot.
The coalition controls the union of its slots and may rush as before.

For counts $x_i^{\rm tick}$ summing to $k$, the honest probability is
\[
        \frac{\prod_i\binom{q_i}{x_i^{\rm tick}}}
                   {\binom{n_{\rm tick}}{k}} .
\]
Sum \eqref{eq:max} over an honest owner's tickets and apply
\eqref{eq:csp} to the union of coalition tickets. The resulting
bounds compare expected ticket counts on the same deviation event.
The honest fraction is measured in tickets. For one seat this is a
weighted election. With several seats an owner can win more than once.

\section{What a single opening can implement}\label{app:tables}

The conversion in Section~\ref{sec:conversion} gave the coalition
two choices. It could request the backup before opening or withhold
rows after seeing the honest openings. We now isolate these choices
in a finite model. The purpose is to determine which information a
dealer must reveal to the coalition, even if the rows can be long.

Let $\Omega$ be a finite outcome space with target law $\mu$.
A trusted dealer sends a verifiable private row to each party.
Each nonempty set $V$ of opening parties has a deterministic decoding
rule using only those rows. A coalition may invoke a fixed independent
backup $\backup$ after seeing its rows. Otherwise, on seeing all
honest rows, it may withhold any subset of its own. These are its only
deviations. The backup always returns an outcome. All randomness is
finite and the parties are computationally unbounded.

For each allowed coalition $A$, specify nonnegative functions $g$
on $\Omega$. For each function require either
$\gamma d_S\le d_0$ or $d_S\ge\alpha d_0$, where
$d_j=\E[\ind D g(Y_j)]$ as in the conversion proof and the factors
may depend on $A,g$. Let $M_{A,g}$ and $m_{A,g}$ be the supremum
and infimum of expected $g$ over coalition strategies in the backup.

\begin{proposition}\label{prop:tables}
A protocol of this form with honest law $\mu$ satisfies all the
comparisons exactly if and only if there is a random table of
outcomes $(Z_V)_{\varnothing\ne V\subseteq N}$ with $Z_N\sim\mu$
having the following properties. Let $I_A$ be its subtable of
nonempty sets contained in $A$. For every value of $I_A$ of positive
probability,
\[
\begin{aligned}
 \E[g(Z_N)\mid I_A]&\ge\gamma M_{A,g} &&\text{for an upper bound},\\
 \E[g(Z_N)\mid I_A]&\le m_{A,g}/\alpha &&\text{for a lower bound}.
\end{aligned}
\]
For each table of positive probability and each $V\supseteq H$,
\[
 \gamma g(Z_V)\le g(Z_N)\ \text{for an upper bound},\qquad
 g(Z_V)\ge\alpha g(Z_N)\ \text{for a lower bound}.
\]
\end{proposition}

\begin{proof}
We first decode every possible subset of the dealer's rows on
the same sample. The coalition can compute $I_A$. If a conditional
inequality fails, it invokes the backup only at that value and plays
sufficiently close to its preferred extreme. If a pointwise
inequality fails, it waits for all honest rows and withholds
$N\setminus V$ only on that table. This set is nonempty in a
violation. In each case the deviation event is exactly the event
on which the inequality fails for the chosen strategy.

Conversely, we share the fixed-length encoding of each $Z_V$ among
the parties of $V$ by exclusive-or, independently across entries.
Each party receives all its shares in one row. For entries outside
$I_A$ the coalition sees only proper subsets of the shares. Their
joint law is uniform and independent of the table. Thus $I_A$
suffices for predicting the full outcome from coalition rows.
Condition on these rows and the strategy's coins for an early
request. The conditional inequalities apply by independence of the
backup. For a late omission use the pointwise inequalities.
The two first deviations are disjoint, so we add their contributions.\qed
\end{proof}

This is finite linear feasibility. Delete tables violating a pointwise
inequality, assign probabilities to the rest and impose the marginal
law of $Z_N$. Multiply each conditional inequality by the probability
of its conditioning event. The number of table entries alone can be
exponential. The comparison rows avoid this enumeration for rankings.

\section{A new comparison after control returns}\label{app:continuation}

An election can prescribe how a party should continue if someone
else has sent a message in its name. Which private state should it
use? Suppose Alice commits to a fair bit, Bob announces a fair bit,
and Alice wins if she opens a match. Assume perfect binding. If a
controller committed on Alice's behalf with fresh randomness, Alice's
own opening fails whenever their bits differ. With probability one
quarter the controller's bit matches Bob's and differs from Alice's.
On precisely those occasions the controller can change a loss to a
win by supplying its opening. If Alice had received that opening at
the handover she would already have won.

\subsection{The state at handover}

We use the broadcast model of Section~\ref{sec:model} for one winner.
Pad a protocol to its worst-case length $r$ with silence. The
prescribed program is defined on every public history, including a
history in which its own earlier broadcasts were changed. A party
may keep its entire state. Given its original tape and the actual
public history, we can replay the program by supplying the actual
broadcasts after it computes its proposed message in each round.
Any efficient update rule is allowed. The controller has its own
memory, which the prescribed program does not receive at handover.

For a coalition $\Gamma$ and a cut after round $\ell$, a controller may
supply all broadcasts of $\Gamma$ through the cut. Compare two
continuations using the same tapes. In the reference continuation
the original programs regain control. In the other, the controller
can also use its own memory in choosing the coalition's messages.
Write $D'$ for an actual message difference \emph{after} the cut
and $i_{\rm ref},i_{\rm alt}$ for the two winners.
We require the individual comparison
\begin{equation}\label{eq:after}
   \alpha\Pr[i_{\rm ref}=i,D']\le\Pr[i_{\rm alt}=i,D']+\nu
                \qquad(i\notin \Gamma).
\end{equation}
It averages over the generated prefix. No conditioning on a
particular public history is required.

\begin{proposition}\label{prop:recovery}
Split $N$ into two nonempty groups $A$ and $H$. Let $\rho$ be the
probability that $A$ wins under honest play. For each of the two groups
assume the initial coalition bound \eqref{eq:csp} for one seat and
the individual bound \eqref{eq:after} at all cuts. Suppose both
factors are at least a constant $\kappa>0$ and the joint errors are
at most $\nu$ in the comparisons below. Then
\begin{equation}\label{eq:rounds}
       \rho(1-\rho)\le n\nu\bigl((1+1/\kappa)^r-1\bigr).
\end{equation}
For a uniform election and groups differing by at most one in size,
negligible error requires $r=\omega(\log n)$.
\end{proposition}

The bound applies even when the controller sends just what a fresh
copy of the honest program would have sent before handover. Then
the public prefix has the honest distribution.

\subsection{Replaying one group}

\begin{proof}
We compare the chance that a fresh tape changes the winning group
at two consecutive cuts. The link between the cuts is a prediction
the rushing group can make before sending.

Let $\Gamma$ be either group and $\overline \Gamma$ its complement.
Draw independent original tapes $\mathcal R$ and independent copies $\mathcal R'$.
Run the honest protocol on $\mathcal R$. After $\ell$ rounds replace the tapes
of $\Gamma$ by $\mathcal R'_{\Gamma}$ and replay its prescribed programs on the
actual transcript through $\ell$. The other group retains its tapes.
Let $W$ and $\widetilde W$ indicate that $\Gamma$ wins the original and replaced
executions, respectively, and write $e_\ell(\Gamma)=\Pr(W\ne\widetilde W)$.
Since the transcript determines the winner, $e_r(\Gamma)=0$.

We first construct the prediction for $\ell<r$. After seeing the
other group's round-$(\ell+1)$ messages, $\Gamma$ can compute its own
honest messages with $\mathcal R_{\Gamma}$. It can therefore assemble the
original transcript through this round before sending. It keeps
$\mathcal R_{\Gamma}$ and simulates the other group on fresh tapes
$\mathcal R'_{\overline \Gamma}$, replaying that group on the assembled transcript.
Let $\widehat W$ indicate that $\Gamma$ wins the simulated continuation.
Replacing the other group at the next cut gives exactly this
experiment. Hence
\begin{equation}\label{eq:prediction}
                 \Pr(W\ne\widehat W)=e_{\ell+1}(\overline \Gamma).
\end{equation}
Because the simulated tapes are independent, the group never has
to infer the other group's original tapes.

We next use the initial coalition comparison. Starting normally on
$\mathcal R$, switch $\Gamma$ to the replacement program at the cut if $\widehat W=0$.
On an actual message difference the new outcome indicator is $\widetilde W$,
and the honest one is $W$. Where $\widehat W=0$ but no message changes,
$\widetilde W=W$. Adding these equal outcomes to the comparison is valid
because $\gamma\le1$. We obtain
\begin{equation}\label{eq:initial}
       \gamma\Pr(\widetilde W=1,\widehat W=0)\le\Pr(W=1,\widehat W=0)+\nu .
\end{equation}

We now interchange the roles of the two tapes of $\Gamma$. Its
prescribed programs have $\mathcal R'_{\Gamma}$, while the controller uses
$\mathcal R_{\Gamma}$ to send the original prefix and retains that state.
Handing control back gives $\widetilde W$. The controller can compute the same
$\widehat W$ as before. If $\widehat W=1$, let it keep sending from its retained state,
giving $W$. Otherwise it hands control back. Sum \eqref{eq:after}
over outsiders and again include the paths on which the switch
changes no message. This gives
\begin{equation}\label{eq:return}
    \alpha\Pr(\widetilde W=0,\widehat W=1)\le\Pr(W=0,\widehat W=1)+|\overline \Gamma|\nu .
\end{equation}
This is the only comparison for which the controller needs a
previously generated prefix.

We combine \eqref{eq:initial} and \eqref{eq:return}. The events on
the left partition $\{\widehat W\ne\widetilde W\}$ and those on the right partition
$\{\widehat W\ne W\}$. By \eqref{eq:prediction} and $1+|\overline \Gamma|\le n$,
\[
 \begin{aligned}
 e_\ell(\Gamma)&\le\Pr(W\ne\widehat W)+\Pr(\widehat W\ne\widetilde W)\\
        &\le(1+1/\kappa)e_{\ell+1}(\overline \Gamma)+n\nu/\kappa .
 \end{aligned}
\]
Alternate the groups until the last round. This bounds each
$e_0(\Gamma)$ by the right side of \eqref{eq:rounds}. Between two
independent executions on $\mathcal R$ and $\mathcal R'$ insert the execution on
$(\mathcal R'_A,\mathcal R_H)$. A change of winning group requires a change in at
least one of the two comparisons. Thus
\[
 2\rho(1-\rho)\le e_0(A)+e_0(H)
            \le 2n\nu\bigl((1+1/\kappa)^r-1\bigr).
\]

For the asymptotic claim, suppose $r=O(\log n)$ on an infinite
subsequence. A nonuniform strategy can choose the cut, comparison
and outsider with largest positive error at each parameter. Thus a
common negligible $\nu$ suffices. The prediction needs only a
constant number of replays. For expected-time programs we require
polynomial expectation for honest play, handover and replay on the
respective distributions used here. The sum of the unconditional
running times bounds the time used on any selected branch, so the
truncation argument of Section~\ref{sec:conversion} applies.
For the balanced partition $\rho(1-\rho)\ge2/9$, whereas the
right side of \eqref{eq:rounds} is negligible.\qed
\end{proof}

\paragraph{Requiring a previous change.}
If \eqref{eq:after} is required only when the controller has
actually changed an earlier message, also assume the initial
individual comparison. Split \eqref{eq:return} according to whether
a previous change occurred. On the changed part apply
\eqref{eq:after}. On the other part start honestly on $\mathcal R'_{\Gamma}$
and simulate $\mathcal R_{\Gamma}$ in parallel. Abandon the switch as soon as
the two proposed prefixes disagree. Whenever they agree throughout,
the transcripts match the controller's prefix tape by tape, so we
can use the initial individual bound for the switch on $\widehat W=1$.
This at most doubles the right side of \eqref{eq:rounds}.

If handover includes the controller's private witnesses, the
reference continuation need not give $\widetilde W$. Then \eqref{eq:return}
does not follow. Definition~\ref{def:fair} alone only governs the
first change starting from honest play.

\end{document}